\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage{xcolor,graphicx,tikz,caption,fancyhdr}
\definecolor{plateink}{HTML}{243D50}
\definecolor{plateteal}{HTML}{006F75}
\definecolor{platewarm}{HTML}{994722}
\definecolor{plategray}{HTML}{83909A}
\hypersetup{pdftitle={Recognizing flat tori from two-particle collision energies},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Spectral theory (math.SP); inverse spectral geometry},pdfkeywords={flat tori; inverse spectral geometry; rooted Jacobi series; two-particle Hamiltonians; analytic perturbation; finite noisy measurements}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}\newcommand{\cK}{\mathcal K}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\title{Recognizing flat tori from two-particle collision energies}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A free particle on a flat torus can reveal the lengths of momentum vectors without revealing how those vectors add. We prove that the collision energies of two distinguishable particles determine every Euclidean flat torus among smooth closed connected Riemannian manifolds. The interaction is constant inside a ball of known radius, zero outside, and normalized by the Euclidean volume of a ball of that radius. The data are the full energy multisets for all positive relative inverse masses and all sufficiently small positive couplings and ranges. The second-order splitting of an isolated free energy gives unordered responses. Matching each response as a function of mass recovers the joint counts of norms and projections for one lattice root at a time. A single root then separates a finite generating patch, including for rational Gram matrices. The ground energy and the ordinary heat trace exclude nonflat competitors. In a four-dimensional isospectral family with each weight within 1.25 percent of its reference value, two noisy readings of 17 and 43 energies distinguish the branches through level crossings. For arbitrary tori in a compact Gram class, a terminating offline procedure chooses finitely many calibrated readings and a positive error tolerance for any prescribed geometric resolution. It gives no useful complexity bound or fixed measurement count.
\end{abstract}

\section{The observation and the inverse question}
A particle moving freely on a flat torus detects the lengths of the vectors in its momentum lattice, with multiplicity. It need not detect whether two short vectors add to a third. On a pair of four-tori with the same ordinary spectrum considered below, six free two-particle states share an energy. On one torus these split into two pairs sharing total momentum within each pair, and two singletons. On the other no two do. At first order, the collision splits the first cluster and shifts the second uniformly. One can see the difference without assigning a momentum to a measured energy. The general question is whether collisions supply enough such incidence information to reconstruct an unknown torus, without knowing in advance which crossing to examine.

Let $X$ be a smooth closed connected Riemannian manifold of dimension $d\ge1$. With the nonnegative scalar Laplacian, consider on $L^2(X\times X)$
\begin{equation}
 H_X(\alpha,g,\eps)=\Delta_x+\alpha\Delta_y+gW_\eps,\qquad
 W_\eps(x,y)=\frac{\one_{\{d_X(x,y)<\eps\}}}{\omega_d\eps^d},
 \label{eq:model}
\end{equation}
where $\omega_d$ is the Euclidean unit-ball volume. We observe the eigenvalues with complete multiplicities, globally ordered if desired, at known scalar settings. The particles are distinguishable. Neither spatial measurements nor symmetry labels, eigenfunctions, or control of the shape of the interaction are assumed. The known normalization is part of the observation. For each fixed positive radius the multiplier is bounded. No limiting point-interaction operator is used.

\begin{theorem}[Exact recognition]\label{th:main}
Let $T$ be a Euclidean flat torus and $X$ a smooth closed connected Riemannian manifold. Suppose that the spectra of \eqref{eq:model} agree, including multiplicities, for every $\alpha>0$, $0<g<g_0$ and $0<\eps<\eps_0$, for some $g_0,\eps_0>0$. Then $X$ is isometric to $T$.
\end{theorem}

One may shrink $\eps_0$ to lie below both injectivity radii. Neither dimension nor volume need be inferred from the ball alone. The equal-mass free pair heat trace is the square of the one-body trace. This gives both quantities and the shell counts. For torus competitors the key step is then to keep the information from a single root coherent across different poles of a mass response (Section~\ref{sec:root}). A finite projected patch suffices to finish the reconstruction (Section~\ref{sec:patch}). Section~\ref{sec:manifold} removes the torus promise for the competitor. Sections~\ref{sec:local} and \ref{sec:compact} give finite noisy results with different promises: the first decodes a particular four-parameter pair of families; the second reconstructs to specified resolution on a compact class.

\paragraph{Relation to previous work.}
Conway and Sloane constructed the four-dimensional lattices used in our example \cite{CS}. Cervi\~no and Hein proved their nonisometry for distinct ordered weights using a refined theta invariant; their squared-inner-product comparison gives, after rescaling, the angular discrepancy between our first two positive shells \cite[proof of Theorem~5.1]{CH}. Br\"uning and Fajman classified the fibres of fixed absolute coordinates and identified them with one-body shells for rationally independent weights \cite[Theorems~2.54 and~3.18]{BF}. We use these fibres to compare first-order collision shifts in Section~\ref{sec:local}. Weighted and rooted theta series are not new invariants. De Quehen asks whether an unlabelled set of Jacobi series determines a quadratic form. Her reconstruction theorem uses the coordinate labels of the roots, and in fact needs only a basis and its pairwise sums \cite[\S5.4, Question~1, Theorem~5.4.1 and Corollary~5.4.3]{deQ}. Woodyatt forms the shell-indexed sets and leaves their converse isometry implication unresolved \cite[\S4.2]{Woodyatt}. Here the projection counts in each \emph{one} series remain together, but different series need not arrive with compatible vector labels. We prove a converse by finite separation and show how to obtain the required series from \eqref{eq:model}.

A mode-resolved precursor is Rabad\'an and Shiu's two-time heat sum, weighted by squared triple products, for the one-loop mass correction \cite[\S7, Eq.~(7.33)]{RS}. Their external mode is specified; our observations are unlabelled collision energies. On a known rectangle with incommensurable side lengths, Novitskii recovers a coordinatewise-even potential up to specified reflections. The data are the first three coefficient functions of the spectral parameter in the coupling expansion of the resolvent-trace difference on the coordinatewise-even subspace \cite[p.~103, Eq.~(44) and Theorem~2.22]{Nov}. Schaefer \cite[Theorem 1]{Sch} recovers a manifold given its spectrum and compatible triple products. Our geometry is unknown and no such compatible tensor is supplied. Nor do we prove that collision energies yield it for an arbitrary manifold. The flatness test uses the existing ball-volume, heat-kernel and holonomy results cited in Section~\ref{sec:manifold}.

\section{Rooted records from unlabelled energies}\label{sec:root}
For any $X$, let $Z_X(t)=\tr e^{-t\Delta_X}$. By min--max the $j$th energy in \eqref{eq:model} tends to its free value as $g\downarrow0$, with displacement at most $g/(\omega_d\eps^d)$. At $\alpha=1$ the limiting multiset has heat trace $Z_X(t)^2$. Taking the positive square root and then extracting successive exponential rates and multiplicities gives the ordinary spectrum. The leading heat term $(4\pi t)^{-d/2}V$ gives $d$ and $V=\vol(X)$.

Write a torus as $T=\R^d/(2\pi\Lambda^*)$, where $\Lambda^*$ uses integral (not $2\pi$-integral) pairings. Its normalized plane waves are $V^{-1/2}e^{ipx}$, $p\in\Lambda$. Denote $S_s=\{p\in\Lambda:|p|^2=s\}$. For $p\in S_s$ define its \emph{rooted record}
\[
 J_p(n,h)=\#\{k\in\Lambda:|k|^2=n,\ \ip{p}{k}=h\}.
\]
No integrality of the real labels $n,h$ is required. A formal series with exponents $(n,h)$ carries the same information. For each $s$ the invariant to be recovered is the multiset of \emph{whole records} $\{J_p:p\in S_s\}$. Knowing the sum over $p$ instead would only record the distribution of two-vector Gram matrices.

Let $F_d(r)$ be the normalized integral of $e^{-irx_1}$ over the Euclidean unit ball. Its Taylor series is
\begin{equation}
 F_d(\sqrt{x})=\sum_{m\ge0}\frac{(-x/4)^m}{m!(d/2+1)_m}.\label{eq:rad}
\end{equation}
Indeed the odd ball moments vanish and the even moments follow by integrating $(1-x_1^2)^{(d-1)/2}x_1^{2m}$ on $[-1,1]$. For $0<\eps<\operatorname{inj}(T)$ the intrinsic ball lifts without overlap. Changing variables from $(x,y)$ to $(x-y,y)$ then gives
\begin{equation}
 \langle p,q|W_\eps|p',q'\rangle=V^{-1}\one_{p+q=p'+q'}F_d(\eps |p-p'|).
 \label{eq:matrix}
\end{equation}
The diagonal translation symmetry here is used to calculate what global energy readings must contain.

\begin{lemma}[The accessible curvature list]\label{lem:list}
Let $a=\min_{k\ne0}|k|$ and $s>0$ be an ordinary shell. For $\alpha>s/a^2$ the energy family determines the multiset, for $p\in S_s$, of
\begin{equation}
 b_p(\alpha,\eps)=-\frac1{V^2}\sum_{k\ne0}
 \frac{F_d(\eps|k|)^2}{(1+\alpha)|k|^2-2\ip pk}.\label{eq:b}
\end{equation}
The radius must be below the injectivity radius. These quantities are the coefficients of $g^2$, half the second derivatives.
\end{lemma}
\begin{proof}
The only free pairs at energy $s$ are $(p,0)$, since every state with $q\ne0$ has free energy at least $\alpha a^2>s$. In the sector of total momentum $p$, the eigenvalue is simple. Bounded analytic perturbation there gives the first shift $g/V$. The other states in the same sector are $(p-k,k)$, all with larger free energy. Subtracting their free energy from $s$ and using \eqref{eq:matrix} in the ordinary second-order perturbation formula yields \eqref{eq:b}. Equivalently, expand a normalized eigenvector to first order on the complement of $(p,0)$, using the bounded reduced free resolvent, and take its collision matrix element against $(p,0)$. The branch therefore equals $s+g/V+g^2 b_p+O(g^3)$. No other eigenvalues enter a sufficiently small neighborhood of $s$ for sufficiently small $g$, because the free full cluster is isolated and the perturbation bounded. Subtract $s+g/V$ from the actual energy entries in this cluster, divide by $g^2$, and take the multiset limit. This does not require tracking measured branches through a crossing.
\end{proof}

\begin{theorem}[Compatible records]\label{th:root}
If two flat tori have the same collision data of Theorem~\ref{th:main}, the roots of each ordinary shell can be paired with multiplicity so that corresponding $J_p$ agree at every $(n,h)$.
\end{theorem}
\begin{proof}
Set $z=1+\alpha$, and write the rescaled negative response as
\begin{equation}
 R_p(z,\eps)=\sum_{k\ne0}\frac{F_d(\eps|k|)^2}{|k|^2}
 \frac1{z-r_{pk}},\qquad r_{pk}=\frac{2\ip pk}{|k|^2}.\label{eq:R}
\end{equation}
It equals $-V^2b_p$ on the physical interval from Lemma~\ref{lem:list}. For fixed positive $\eps$ the coefficients are summable. Indeed Parseval on the periodized normalized ball gives $\sum_{k\in\Lambda}F_d(\eps|k|)^2=V/(\omega_d\eps^d)$, and $|k|\ge a$ in the sum. All $r_{pk}$ are real with $|r_{pk}|\le 2\sqrt{s}/|k|$. They form a bounded set with possible accumulation only at zero. On compact sets avoiding zero and the possible poles the series converges normally. At a fixed $r\ne0$ only vectors of squared length at most $4s/r^2$ contribute a residue. Removable poles are assigned residue zero.

Fix $\eps$ and delete zero and the possible poles for both shell lists from the complex plane. The remainder is connected (all deleted points are real, bounded, and can be bypassed through either half-plane). On the physical interval the two unordered lists agree, so the following polynomial in $u$ has identical coefficients for both tori:
\[
             \prod_{p\in S_s}\big(u-R_p(z,\eps)\big).
\]
By analytic continuation the coefficients agree throughout the domain. Substitute a function from the first list for $u$ in the second product. A finite product of holomorphic functions on a connected domain is identically zero only if a factor is. Cancel the matching linear polynomial and repeat, including multiplicity. Thus one permutation at this radius matches the responses as functions on $\mathbb C\setminus\{0\}$, meromorphic there. No independent reordering at different poles is allowed.

Take distinct admissible radii tending to an interior radius. There are only finitely many shell permutations. Pass to one subsequence with constant permutation. For every matched $p,p'$ and every fixed $r\ne0$, the residues agree on the subsequence. On either side they are finite sums
\begin{equation}
 \sum_{0<n\le 4s/r^2}\frac{J_p(n,rn/2)}{n}F_d(\eps\sqrt n)^2,\label{eq:residues}
\end{equation}
over ordinary norms. These sums are entire in $\eps$, so they agree identically. This step uses the same subsequence for the \emph{functions}, before considering any of the residues. The full infinite sum is never Taylor expanded at radius zero.

To distinguish the finitely many columns of \eqref{eq:residues}, the coefficient of $x^m$ in $F_d(\sqrt x)^2$ is nonzero: all terms of the Cauchy product have sign $(-1)^m$. For distinct positive $n_1,\ldots,n_N$, a linear relation among $F_d(\eps\sqrt{n_i})^2$ consequently yields $\sum_i c_i n_i^m=0$ for $0\le m<N$ by Taylor expansion. The Vandermonde determinant is nonzero. Hence the counts agree for each nonzero $h$ on setting $r=2h/n$. For $n>0$, subtract all nonzero projection counts from the ordinary shell total to obtain $J_p(n,0)$. The $n=0$ term is fixed. No residue at the accumulation point is used. The zero root, if included, has exactly the ordinary shell totals at projection zero.
\end{proof}

\section{One finite record completes the lattice}\label{sec:patch}
\begin{proposition}[A generating patch]\label{prop:patch}
Let $\Lambda,\Lambda'$ have rank $d$ and the same covolume. Choose $R>0$ such that $\Lambda\cap\overline B_R$ generates $\Lambda$. There exists $p\ne0$ in $\Lambda$ with the following property. If some $p'\in\Lambda'$ satisfies $J_p(n,h)=J_{p'}(n,h)$ for all $n\le16R^2$ and all $h$, then $\Lambda$ and $\Lambda'$ are orthogonally equivalent.
\end{proposition}
\begin{proof}
Choose $p$ outside every orthogonal hyperplane to a nonzero $k\in\Lambda\cap\overline B_{4R}$. To see this is possible take independent lattice vectors $v_1,\ldots,v_d$. With $H$ antipodal forbidden pairs, the grid of vectors $\sum_i t_iv_i$ with $t_i\in\{0,\ldots,H\}$ contains $(H+1)^d$ points. Each hyperplane excludes at most $(H+1)^{d-1}$ since one coefficient is nonzero. At least one grid point survives, nonzero when $H>0$. For an empty forbidden set choose any nonzero vector. The record of $p'$ implies the same absence of short orthogonal vectors in $\Lambda'$.

Projection by $p$ separates every pair of distinct vectors in $\overline B_{2R}$, since the difference has length at most $4R$. The same holds for $p'$. Matching numerical projection labels in the record therefore defines a unique norm-preserving bijection $\phi$ of the radius-$2R$ patches. For $u,v$ of length at most $R$, both $\phi(u)+\phi(v)$ and $\phi(u+v)$ belong to the target radius-$2R$ ball and have projection $\ip p{u+v}$. They coincide. Polarization now gives $\ip{\phi(u)}{\phi(v)}=\ip uv$ on the radius-$R$ patch. Take $d$ independent vectors there. Their Gram matrix determines an orthogonal map $L$ carrying them to their images. Pairing with the same spanning frame gives $Lu=\phi(u)$ throughout that patch. Consequently $L\Lambda\subseteq\Lambda'$ because the patch generates. Equal covolumes make the index one. No independent frame was presumed primitive.
\end{proof}

A bounded generating ball exists because a lattice has a finite basis. The volume of the torus determines the covolume of its momentum lattice. Theorem~\ref{th:root} and Proposition~\ref{prop:patch} therefore prove recognition among all tori. Even equality of the \emph{sets} of rooted records shell by shell is sufficient algebraically: a matching record supplies the ordinary norm counts by summation over $h$, hence the covolume. Root multiplicities in the experimentally inferred multiset cause no problem. Unlike a globally injective projection, finite separation works for rational forms. The outer radius $4R$ is important: in $\Z^2$, $p=(1,2)$ has no orthogonal nonzero vector of length at most $2$, yet both $(0,1)$ and $(2,0)$ project to $2$ inside $\overline B_2$ (Figure~\ref{fig:patch}).

\begin{figure}[!htb]
\centering% Generated by figures/make_figures.py from exact inputs.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round, line join=round]
\draw[plategray,line width=.55pt] (0,0) circle[radius=2.44cm];
\draw[plateink,dashed,line width=.65pt] (0,0) circle[radius=1.22cm];
\draw[plategray!65,->] (-2.61,0)--(2.61,0);
\draw[plategray!65,->] (0,-2.59)--(0,2.59);
\fill[plategray!75!plateink] (-2.44000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.83000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.83000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.83000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.83000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.83000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,-1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-1.22000,1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,-1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (-0.61000,1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,-2.44000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,-1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.00000,2.44000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,-1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (0.61000,1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,-1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.22000,1.83000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.83000,-1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.83000,-0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.83000,0.00000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.83000,0.61000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (1.83000,1.22000) circle[radius=1.05pt];
\fill[plategray!75!plateink] (2.44000,0.00000) circle[radius=1.05pt];
\draw[platewarm,line width=1.2pt] (0.00000,0.61000) -- (1.22000,0.00000);
\draw[->,plateteal,line width=1.2pt] (0.00000,0.00000) -- (1.22000,-0.61000);
\fill[platewarm] (0.00000,0.61000) circle[radius=2.35pt];
\fill[platewarm] (1.22000,0.00000) circle[radius=2.35pt];
\node[anchor=south east,text=platewarm] at (-0.10000,0.66000) {$u$};
\node[anchor=south west,text=platewarm] at (1.25000,0.07000) {$v$};
\node[anchor=west,text=plateteal] at (1.27000,-0.64000) {$v-u$};
\node[anchor=east,fill=white,inner sep=1.0pt] at (-1.08000,-0.48000) {$2$};
\node[anchor=east,fill=white,inner sep=1.0pt] at (-1.92000,-1.56000) {$4$};
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (3.10000,1.75000) {A repeated projection};
\node[anchor=west] at (3.10000,1.18000) {$u=(0,1),\quad v=(2,0)$};
\node[anchor=west] at (3.10000,0.61000) {$\langle p,u\rangle=\langle p,v\rangle=2$};
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (3.10000,-0.29000) {The orthogonal difference};
\node[anchor=west] at (3.10000,-0.86000) {$v-u=(2,-1),\quad \langle p,v-u\rangle=0$};
\node[anchor=west] at (3.10000,-1.43000) {$2< |v-u|=\sqrt{5}<4$};
\end{tikzpicture}\par
\caption{Why a radius-$2R$ orthogonality check is insufficient. In $\Z^2$ with $R=1$ and $p=(1,2)$, the marked points in the dashed disk have the same projection. Their difference, drawn from the origin, is outside that disk but inside the radius-$4R$ guard. A separating root rules out such differences, not just orthogonal vectors in the smaller disk.}\label{fig:patch}
\end{figure}

\paragraph{A finite invariant, conditional on the ordinary spectrum.}
Let $D=\operatorname{covol}(\Lambda)$ and $a$ its shortest length. Minkowski's second theorem gives independent vectors of lengths at most $L=2^dD/(\omega_da^{d-1})$. With $R=\max(1,d/2)L$, their centered parallelepiped has radius at most $dL/2$. Subtracting their integer multiples leaves every coset represented in $\overline B_R$, so this ball generates. Its forbidden count $H=(\#(\Lambda\cap\overline B_{4R})-1)/2$ is spectral. The grid proof bounds $|p|\le dHL$. Thus shell records for $s\le S=(dHL)^2$ truncated at $16R^2$ suffice. This is not a finite set of raw energy readings: exact residue extraction still used analytic continuation.

There is a useful further compression if the entire ordinary spectrum is already given exactly. Its class of isospectral tori is finite by a result of Kneser, recalled in \cite[p.~619]{Sun}. Indeed the Gram matrix of a short independent frame has entries given by triples of ordinary squared norms at most $4L^2$, hence finitely many possibilities. Its sublattice has index $b\le L^d/D$. Every permitted full lattice lies between that sublattice and its $1/b$ dilation, leaving finitely many possibilities. For any two nonisometric candidates choose a separating root $p$ as above. For each competing root on its shell there must be a difference at some nonzero projection count (otherwise shell totals fill the zeros). Some finite residue difference \eqref{eq:residues} is then nonzero as an entire function. It stays nonzero for all sufficiently small positive radii. Take a common such radius interval for the finitely many pairs and roots. At any radius in it the characteristic polynomials of curvature lists on at least one shell differ as functions of mass for each pair. A nonzero analytic coefficient difference has isolated real zeros. For this chosen radius, outside the finite union of these discrete exceptional sets on $\alpha>S/a^2$, a single mass and radius distinguish the finite class through its lists of curvatures. This gives neither an effective numerical mass prescription for a real baseline nor stability of the derivative inference.

If $d,D$ are known exactly, this same enumeration needs only the ordinary prefix through squared~norm $4L^2$, with all multiplicities and a guard entry above that cutoff. Its first positive value supplies $a$ and thus $L$. Enumerate the independent-frame Gram matrices and allowed overlattices just described, checking consistency with the prefix and exact $D$. The resulting finite list contains the unknown torus. For each pair of nonisometric candidates some positive interacting setting and finite sorted index must separate them by Theorem~\ref{th:main}; the continuity proved in Section~\ref{sec:compact} permits rational settings. This candidate construction uses exact equality tests on exact baseline data. It is distinct from the noisy reconstruction below.

The absolute low-shell cutoff cannot in general depend only on $d,D$. Given a nonisometric isospectral pair $B,B'$ of rank $q$, take $t^{-q}\Z\perp tB$ and $t^{-q}\Z\perp tB'$. They have equal ordinary spectra and fixed covolume. For large $t$ all roots up to any given positive squared-norm cutoff belong to the first line and span it. Their entire records see $B$ only through its ordinary length counts, so agree on the two sides. Any isometry would preserve that line and hence identify the orthogonal complements, which is impossible. This obstruction concerns low-root records, not equality of full collision data.

\section{Excluding a nonflat competitor}\label{sec:manifold}
The excited-state calculation used translation symmetry. For a general $X$, connectedness still makes the free pair ground state simple, with normalized constant eigenfunction $1/V$ on $X\times X$. At fixed $\eps>0$ bounded perturbation theory identifies the right derivative of its energy with the expectation of $W_\eps$. Thus
\[
 A_X(\eps)=\partial_g E_1(\alpha,0,\eps)
 =\frac1{V^2\omega_d\eps^d}\int_X\vol(B_x(\eps))\,dx.
\]
Define $c_4$ to be the fourth coefficient in $VA_X(\eps)=1+c_2\eps^2+c_4\eps^4+O(\eps^6)$, and $H_2$ by $Z_X(t)\sim(4\pi t)^{-d/2}(V+H_1t+H_2t^2+\cdots)$. Let $A,B,C$ denote the integrals of $|\mathrm{Rm}|^2$, $|\mathrm{Ric}|^2$, $\mathrm{Scal}^2$, respectively. The ball formula of Gray and Vanhecke \cite[Theorem 3.3]{GV} and the scalar heat coefficient \cite[Eq.~(4.28)]{Vas} give
\[
 360(d+2)(d+4)Vc_4=-3A+8B+5C,\qquad
 360H_2=2A-2B+5C .
\]
The divergence terms integrate to zero on a closed manifold. Adding four times the heat identity to the ball identity gives the nonnegative observable
\begin{equation}
 72\big[(d+2)(d+4)Vc_4+4H_2\big]
 =\int_X (|\mathrm{Rm}|^2+5\mathrm{Scal}^2).\label{eq:flat}
\end{equation}
Gray and Vanhecke already use pointwise ball-volume and spectral conditions for flatness \cite[Theorem 4.1(vii)]{GV}. Here only the averaged coefficient is needed and the collision ground slope supplies it. The integration is of an ordinary local geometric expansion on a compact manifold, not an exchange of limits in \eqref{eq:R}. As a check on why $c_4$ matters, the product of a round unit three-sphere and a closed hyperbolic three-manifold of sectional curvature $-1$ has $|\mathrm{Rm}|^2=|\mathrm{Ric}|^2=24$ and scalar curvature zero. Its first two integrated heat corrections vanish but $c_4=1/240$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The derived ordinary spectra and the functions $VA_X(\eps)$ agree for the competitor and the torus. For a flat torus $VA_T(\eps)=1$ throughout the embedded range and $H_2=0$. Thus the left side of \eqref{eq:flat} vanishes for $X$. Nonnegativity and smoothness force the full curvature tensor of $X$ to vanish. Sunada's proposition \cite[p.~619]{Sun} says that among compact flat manifolds the scalar spectrum determines the order of the holonomy group. That order is one for $T$, so $X$ is a torus as well. Theorem~\ref{th:root} and Proposition~\ref{prop:patch} identify their momentum lattices up to an orthogonal map, which also identifies the dual configuration tori.
\end{proof}

\section{A finite readout in an isospectral four-dimensional family}\label{sec:local}
The exact result does not prescribe which eigenvalues a finite experiment should read. Here a specific promised family permits an explicit protocol. Set
\begin{equation}
 S=\begin{pmatrix}0&-1&-1&-1\\1&0&1&-1\\1&-1&0&1\\1&1&-1&0\end{pmatrix},\quad
 B_\pm=\pm3I+S,\qquad
 \Lambda_\pm(a)=\diag(\sqrt{a_i/12})B_\pm\Z^4.\label{eq:CS}
\end{equation}
Use these as the momentum lattices and $a^0=(1,11/10,27/20,2)$. The weights are ordered and distinct throughout the box below, so the two branches at fixed weights are isospectral for the ordinary Laplacian and not isometric \cite[Theorem 5.1]{CH}. Write $q(z)=\sum_i a_i(B_\pm z)_i^2/12$ for the squared momentum norm, and $c=V^{-1}=\sqrt{\prod_i a_i}/(16\pi^4)$. Since $B_\pm^TB_\pm=12I$, $q(z)\ge\min_i a_i\,|z|^2$ and the physical injectivity radius is at least $\pi/\sqrt{\max_i a_i}$.

\paragraph{An exact six-state crossing.}
At $a=a^0$, $\alpha=17/15$ and $E=37/15$, the one-body squared norms through $E$, multiplied by $240$, are
\[
   0,269,285,325,429,516,540,568,588,592 .
\]
These are obtained by evaluating $240q(z)$ on $z_i\in\{-1,0,1\}$ with $|z|^2\le2$; all other modes have energy at least three. The positive listed norms have multiplicity two. Writing $k,l$ for the scaled one-body energies, the only solutions to $15k+17l=8880$ are $(269,285)$ and $(592,0)$. Before the diagonal scaling of \eqref{eq:CS}, representatives of the three positive shells are
\[
 p_\pm=(\pm3,1,1,1),\quad q_\pm=(-1,\pm3,-1,1),\quad r=(2,4,0,2).
\]
In the plus case $p_++q_+=r$. In the minus case none of $\pm p_-\pm q_-$ equals $\pm r$. Thus the compressed collision matrix has two two-state blocks and two singletons in one case and six singletons in the other. Its slopes divided by $c$ are $(1-f,1-f,1,1,1+f,1+f)$ versus six ones, where $f=F_4(\eps\sqrt{19}/4)>0$ at $\eps=1$ by the cosine integral.

The same pair also illustrates compatible records. The inner products of a first-shell root with the vectors of the second positive shell are $\pm19/240$ in the plus lattice and $\pm7/240$ in the minus lattice. The corresponding nonzero pole locations for these columns are $\pm38/285$ and $\pm14/285$. These are not experimental mass settings; they are read by continuation and radial separation. A direct positive-mass check at $(\alpha,\eps)=(2,1)$ yields
\[
 -0.00147934543602\ \le R_{p_+}(3,1)-R_{p_-}(3,1)
 \le -0.00060025456662 .
\]
For this interval, pair $k,-k$ in \eqref{eq:R}. The common summand $F_4(\sqrt n)^2/(3n)$ cancels from the difference by isospectrality. The remaining summands are $F_4(\sqrt n)^2 r^2/[3n(9-r^2)]$. After truncating at $n=N=100$, the nonnegative tail is at most $4s\sum_{n_k>N}F_4(\sqrt{n_k})^2/[3(9-4s/N)N^2]$ on either side. Enumerating $|z|^2\le100$ leaves 28,606 nonzero momenta of squared norm at most $100$ on each side. The partial sums of \eqref{eq:rad} through 40 and 41 enclose the transform on all of them. Summing squared intervals outward, with zero as lower bound if the interval contains zero, bounds both the finite difference and the mass to subtract from the Parseval total $320\pi^2/\sqrt{297}$. This is an infinite-operator sign check, not an extrapolation from a finite diagonalization.

\paragraph{Why the order of response matters.}
In the same family with $a_i$ linearly independent over $\Q$, each norm shell has fixed absolute coordinates $|Bz|$. At a nonresonant mass (all ordered pairs of ordinary shells have distinct energies), every first-order shift agrees between the two tori. Here is the fibre argument. Membership of a coordinate vector $v$ is equivalent to $B_\pm^Tv\equiv0\pmod{12}$. All coordinates of $v$ have the same parity. Modulo three the image is the plane $(-b,a,a-b,a+b)$: it has rank two, and each nonzero word has exactly one zero coordinate. For fixed even absolute coordinates the two fibres coincide since $6v=0\pmod{12}$, and reflection in a coordinate divisible by six preserves them. For fixed odd absolute coordinates, modulo four the four rows of $B_\pm^T$ impose the same condition on signed odd residues: flipping one sign changes each row sum by two. Switching branches changes each sum by two as well. Thus exactly one sign parity is selected, reversed on switching branches. More explicitly all row sums agree modulo four up to sign for odd $v$, since the difference or sum of two rows has two coefficients $2\pmod4$ and the other coefficients zero. If one coordinate vanishes modulo three the nonzero three signs are fixed up to simultaneous negation by the ternary plane; modulo four fixes the remaining sign. Both fibres are antipodal pairs. If all coordinates vanish modulo three each fibre has eight elements and any one reflection interchanges them.

For two even shells the collision matrices coincide. For an even and an eight-point shell, reflect the coordinate divisible by six; for two eight-point shells use any one common reflection. Such reflections preserve the norm and \eqref{eq:matrix}. When one shell is an odd antipodal pair $\{\pm p\}$ and the other has different absolute coordinates, a repetition of total momentum would require $q'-q=2p$ for points of the latter shell. Since every coordinate of $p$ is nonzero, the common absolute coordinates of $q,q'$ would have to be those of $p$. Thus all blocks are scalar. For two copies of the same antipodal shell, the sole nonscalar block has total momentum zero and off-diagonal $cF_4(2\eps|p|)$. These cases exhaust the shell pairs. The excluded masses form a countable set. This blindness statement is about a rationally independent subfamily and is not inferred from the rational example above.

\begin{theorem}[Two prefixes]\label{th:prefix}
Promise that the same torus from \eqref{eq:CS} is used throughout, with $|a_i/a_i^0-1|\le1/80$. Read the first 17 energies $y_j$, sorted with multiplicities, in a first exposure with $|\alpha_b-1|\le10^{-6}$, $0.02\le g_b\le0.10$, $0.8\le\eps_b\le1.2$, and per-entry error at most $\nu=10^{-6}$. Put, for $i=1,\ldots,4$,
\begin{align}
 m_i&=\tfrac14\sum_{j=4i-2}^{4i+1}y_j-y_1,&
 \widehat a_i&=\tfrac32m_i-\tfrac18\sum_{j=1}^4 m_j,\nonumber\\
 \widehat\alpha&=(7m_2-3m_1-m_3+m_4)/(4m_2).\label{eq:mass}
\end{align}
Command $(\widehat\alpha,1/10,1)$ with absolute delivery errors at most $(10^{-7},10^{-6},10^{-5})$. In the second exposure read the first \emph{43} energies $z_j$ with per-entry error at most $\sigma=10^{-5}$. Then
\[
 Q(z)=\min_{34\le j\le38}(z_{j+5}-z_j)
 \begin{cases}
 >5.1035847\times10^{-5}, &\text{plus branch},\\
 <4.8905011\times10^{-5}, &\text{minus branch}.
 \end{cases}
\]
In particular the threshold $5\times10^{-5}$ distinguishes the branches. Separate arbitrary common additive offsets in the two exposures are allowed. Energy gain, control units and interaction law are fixed, and multiplicities must be complete. On the correctly identified branch, $\max_i|\widehat a_i-a_i|<1.046\times10^{-5}$ and the natural common-coordinate identification has both Lipschitz constants below $1.00000382$.
\end{theorem}

This decoder uses the second prefix through entry 43: its last six-entry window runs from 38 to 43 (Figure~\ref{fig:windows}). The statistic is a shortest-interval length \cite[\S2.2]{Saw}. What must be proved here is why that interval, in those global ranks, separates the geometries despite the spectators.

\begin{figure}[!htb]
\centering% Generated by figures/make_figures.py from exact inputs.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round, line join=round]
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (0.00000,2.48000) {Five candidate windows};
\node[font=\footnotesize] at (0.00000,1.93000) {34};
\draw[plategray!28,thin] (0.00000,1.64000) -- (0.00000,-0.15000);
\node[font=\footnotesize] at (0.58000,1.93000) {35};
\draw[plategray!28,thin] (0.58000,1.64000) -- (0.58000,-0.15000);
\node[font=\footnotesize] at (1.16000,1.93000) {36};
\draw[plategray!28,thin] (1.16000,1.64000) -- (1.16000,-0.15000);
\node[font=\footnotesize] at (1.74000,1.93000) {37};
\draw[plategray!28,thin] (1.74000,1.64000) -- (1.74000,-0.15000);
\node[font=\footnotesize] at (2.32000,1.93000) {38};
\draw[plategray!28,thin] (2.32000,1.64000) -- (2.32000,-0.15000);
\node[font=\footnotesize] at (2.90000,1.93000) {39};
\draw[plategray!28,thin] (2.90000,1.64000) -- (2.90000,-0.15000);
\node[font=\footnotesize] at (3.48000,1.93000) {40};
\draw[plategray!28,thin] (3.48000,1.64000) -- (3.48000,-0.15000);
\node[font=\footnotesize] at (4.06000,1.93000) {41};
\draw[plategray!28,thin] (4.06000,1.64000) -- (4.06000,-0.15000);
\node[font=\footnotesize] at (4.64000,1.93000) {42};
\draw[plategray!28,thin] (4.64000,1.64000) -- (4.64000,-0.15000);
\node[font=\footnotesize] at (5.22000,1.93000) {43};
\draw[plategray!28,thin] (5.22000,1.64000) -- (5.22000,-0.15000);
\draw[plateteal,line width=1.05pt] (0.00000,1.46000) -- (2.90000,1.46000);
\fill[plateteal] (0.00000,1.46000) circle[radius=1.6pt];
\fill[plateteal] (0.58000,1.46000) circle[radius=1.05pt];
\fill[plateteal] (1.16000,1.46000) circle[radius=1.05pt];
\fill[plateteal] (1.74000,1.46000) circle[radius=1.05pt];
\fill[plateteal] (2.32000,1.46000) circle[radius=1.05pt];
\fill[plateteal] (2.90000,1.46000) circle[radius=1.6pt];
\draw[plateteal,line width=1.05pt] (0.58000,1.12000) -- (3.48000,1.12000);
\fill[plateteal] (0.58000,1.12000) circle[radius=1.6pt];
\fill[plateteal] (1.16000,1.12000) circle[radius=1.05pt];
\fill[plateteal] (1.74000,1.12000) circle[radius=1.05pt];
\fill[plateteal] (2.32000,1.12000) circle[radius=1.05pt];
\fill[plateteal] (2.90000,1.12000) circle[radius=1.05pt];
\fill[plateteal] (3.48000,1.12000) circle[radius=1.6pt];
\draw[plateteal,line width=1.05pt] (1.16000,0.78000) -- (4.06000,0.78000);
\fill[plateteal] (1.16000,0.78000) circle[radius=1.6pt];
\fill[plateteal] (1.74000,0.78000) circle[radius=1.05pt];
\fill[plateteal] (2.32000,0.78000) circle[radius=1.05pt];
\fill[plateteal] (2.90000,0.78000) circle[radius=1.05pt];
\fill[plateteal] (3.48000,0.78000) circle[radius=1.05pt];
\fill[plateteal] (4.06000,0.78000) circle[radius=1.6pt];
\draw[plateteal,line width=1.05pt] (1.74000,0.44000) -- (4.64000,0.44000);
\fill[plateteal] (1.74000,0.44000) circle[radius=1.6pt];
\fill[plateteal] (2.32000,0.44000) circle[radius=1.05pt];
\fill[plateteal] (2.90000,0.44000) circle[radius=1.05pt];
\fill[plateteal] (3.48000,0.44000) circle[radius=1.05pt];
\fill[plateteal] (4.06000,0.44000) circle[radius=1.05pt];
\fill[plateteal] (4.64000,0.44000) circle[radius=1.6pt];
\draw[plateteal,line width=1.05pt] (2.32000,0.10000) -- (5.22000,0.10000);
\fill[plateteal] (2.32000,0.10000) circle[radius=1.6pt];
\fill[plateteal] (2.90000,0.10000) circle[radius=1.05pt];
\fill[plateteal] (3.48000,0.10000) circle[radius=1.05pt];
\fill[plateteal] (4.06000,0.10000) circle[radius=1.05pt];
\fill[plateteal] (4.64000,0.10000) circle[radius=1.05pt];
\fill[plateteal] (5.22000,0.10000) circle[radius=1.6pt];
\node[font=\footnotesize] at (2.59000,-0.47000) {Ordered index in the second exposure};
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (6.05000,2.48000) {Guaranteed decision};
\draw[plateink,->] (6.12000,0.10000) -- (11.77000,0.10000);
\draw[plategray,dashed] (8.94500,0.10000) -- (8.94500,1.81000);
\node[font=\footnotesize,anchor=south] at (8.94500,1.84000) {threshold};
\draw[plateteal,->,line width=1.4pt] (7.70766,1.00000) -- (6.17650,1.00000);
\draw[plateteal,line width=.9pt,fill=plateteal] (7.70766,1.0) circle[radius=2pt];
\node[font=\footnotesize,text=plateteal] at (6.94208,1.38000) {minus};
\draw[platewarm,->,line width=1.4pt] (10.11551,1.00000) -- (11.71350,1.00000);
\draw[platewarm,line width=.9pt,fill=platewarm] (10.11551,1.0) circle[radius=2pt];
\node[font=\footnotesize,text=platewarm] at (10.91450,1.38000) {plus};
\draw[plateink] (6.68500,0.10000) -- (6.68500,0.00000);
\node[font=\footnotesize] at (6.68500,-0.16000) {4.8};
\draw[plateink] (7.81500,0.10000) -- (7.81500,0.00000);
\node[font=\footnotesize] at (7.81500,-0.16000) {4.9};
\draw[plateink] (8.94500,0.10000) -- (8.94500,0.00000);
\node[font=\footnotesize] at (8.94500,-0.16000) {5.0};
\draw[plateink] (10.07500,0.10000) -- (10.07500,0.00000);
\node[font=\footnotesize] at (10.07500,-0.16000) {5.1};
\draw[plateink] (11.20500,0.10000) -- (11.20500,0.00000);
\node[font=\footnotesize] at (11.20500,-0.16000) {5.2};
\node[] at (8.94500,-0.55000) {$10^5 Q(z)$};
\end{tikzpicture}\par
\caption{Readout under the promises of Theorem~\ref{th:prefix}. Left: five overlapping windows of six entries cover indices 34 through 43. Horizontal positions denote ranks, not energy spacings. Right: the minimum of their spans falls on a prescribed side of the threshold. Filled endpoints and arrows denote inclusive certified bounds after readout error. The strict decimal bounds in the theorem are rounded outward.}\label{fig:windows}
\end{figure}

\paragraph{A compression bound.}
For a free spectral coordinate projection $P$, put $A=PHP$, $B=PH(1-P)$ and suppose the omitted free energies are at least $T>U$. Positivity of $gW$ and completion of the square on the complement give
\begin{equation}
 H\ \ge\ (A-BB^*/(T-U))\oplus U I.\label{eq:block}
\end{equation}
For $X=PWP$, $BB^*=g^2(M_W X-X^2)$ with $M_W=1/(\omega_d\eps^d)$, since $W^2=M_WW$. Ritz values $\mu_j(A)\le U$ therefore bound the corresponding true values from above, and lie at most $\|BB^*\|/(T-U)$ above them by min--max. If all $r$ Ritz values are at most $U$, then all eigenvalues of $A-BB^*/(T-U)$ are also at most $U$. The sum of the lowest $r$ comparison values in \eqref{eq:block} is therefore its trace. The mean loss is at most $\tr(BB^*)/[r(T-U)]\le g^2M_W c/(T-U)$, since $\tr X=rc$. This trace estimate cannot be applied to individual energies.

\paragraph{Feedback from the first prefix.}
Write $\eta=1/80$, $n_i=q(e_i)=(8a_i+\sum a_j)/12$, $E=(a_1+4a_2+a_4)/3$, $\alpha_*=(E-n_1)/n_2$, $s_b=(1+\alpha_b)/2$, and $d_b=10^{-6}$. Bounds $n_{i,\pm}=(1\pm\eta)n_i(a^0)$ and $c_{\pm}=c(a^0)(1\pm\eta)^2$ will be used throughout. The ground coordinate in sector zero and the two coordinates in sector $e_i$ (first component $0$ or $e_i$) have compressed means $g_bc$ and $s_bn_i+g_bc$. Inverted sectors supply the other copy of each pair. The respective complement bounds are $T_0=(2-d_b)(1-\eta)$ and $T_1=3(1-d_b)(1-\eta)$ by the integer coefficient squared lengths. With $\bar g=0.1$ put $U_0=\bar gc_+$ and $U_i=(1+d_b)n_{i,+}+2\bar gc_+$. All retained Ritz values lie below these bounds by positivity and the trace bound on $X$. Other global free states have energy at least $\min(2(1-d_b)(1-\eta),(2-d_b)n_{1,-})$: they either have a nonunit nonzero coefficient or have both coefficients nonzero. This is above $U_4$ by more than $0.1649$. Each quartet and the ground are separated by comparing $(1-d_b)n_{i,-}$ to $U_{i-1}$, with gap greater than $0.03758$ for adjacent quartets. Thus these are the globally measured prefixes.

Let $b_0=\bar g^2\bar M c_+/(T_0-U_0)$ and $b_i=\bar g^2\bar M c_+/(T_1-U_i)$, with $\bar M=2/(\pi^2 0.8^4)$. The five bounds in units $10^{-6}$ are less than $(2.839731,3.068877,3.186581,3.524530,4.866386)$. As both feedback formulas are invariant under a common shift of the $y_j$, set that offset to zero in the error calculation. Write $r_i=\delta_i+e_i$ where $-b_i\le\delta_i\le0$ is the actual compression loss with sign and $|e_i|\le\nu$ the readout error of a mean or ground level. Then $m_i=s_bn_i+r_i-r_0$. For $t=\alpha_*-7/4$ use $4E=n_1+7n_2-n_3+n_4$. Direct substitution in \eqref{eq:mass} gives
\[
 \widehat\alpha-\alpha_*=
 \frac{-3r_1-4tr_2-r_3+r_4+(3+4t)r_0}{4(s_bn_2+r_2-r_0)}.
\]
Here $-3/4<t<0$. The error coefficients in the numerator have absolute sum eight. Its deterministic magnitude is bounded by the larger of $3b_1+b_3$ and $3b_0+b_4+4t(b_0-b_2)$ maximized over the interval for $t$. Obtain that interval by dividing the endpoint bounds for $E-n_1$ by the opposite endpoints for $n_2$, then subtracting $7/4$. Lower-bound $m_2$ by $(1-d_b/2)n_{2,-}-b_2-2\nu>0$. Including hardware error gives $|\alpha-\alpha_*|\le d_\alpha<4.853171\times10^{-6}$ and $|d_*|=|n_2(\alpha-\alpha_*)|\le h<5.835180\times10^{-6}$, with actual $\alpha>1$. In obtaining $h$ use the unrounded bound for $d_\alpha$.

Similarly $\widehat a_i-s_ba_i=(11r_i-\sum_{j\ne i}r_j)/8-r_0$. Bound the deterministic bias between $-11b_i/8$ and $b_0+\sum_{j\ne i}b_j/8$, the readout contribution by $11\nu/4$, and the scale bias by $d_b(1+\eta)a_i^0/2$. The four resulting errors in units of $10^{-6}$ are bounded by $(7.543168,7.688423,8.279666,10.453781)$, using unrounded inputs. For $r=\max_i \mathrm{error}_i/[(1-\eta)a_i^0]$, the inferred momentum quadratic form lies between $1-r$ and $1+r$ times the true one. On the correctly identified branch the configuration Gram matrix in the dual basis is $(2\pi)^2$ times the inverse momentum Gram matrix. Inverting the form inequalities bounds the two Lipschitz constants of the map matching basis coordinates by $(1-r)^{-1/2}$.

\paragraph{Counting the free states in the second exposure.}
Enumerate the 129 pairs $(z,w)\in\Z^4\times\Z^4$ with $|z|^2+|w|^2\le2$; the others have free energy at least $3(1-\eta)$. For each pair form the quadratic polynomial
\[
      P=n_2(q(z)-E)+(E-n_1)q(w).
\]
For the six target states this polynomial vanishes identically. Two spectator pairs have $w=0$ and energies $A=(4a_1+a_3+a_4)/3$, $B=(a_1+a_2+4a_3)/3$. The remaining rows are certified uniformly above or below $E$:
\[
\begin{array}{c@{\qquad}rrrrr}
 &\text{below}&\text{target}&A&B&\text{above}\\\midrule
 +\text{ or }- &33&6&2&2&86 .
\end{array}
\]
For reproducibility, loop over coefficient arrays of length eight with entries $0,\pm1$ and squared sum at most two. Expand $P$ at $a_i=a_i^0(1+\eta u_i)$. Enclose a pure even nonconstant monomial in $[0,1]$ and all other nonconstant monomials in $[-1,1]$, keeping its coefficient's sign. Exclude the two named spectator forms. For $P(0)<0$ lower-bound $-P$, and for $P(0)>0$ lower-bound $P$ ($0$ here denotes the central $u$). Divide a nonnegative bound by $n_{2,+}$, a negative bound by $n_{2,-}$, then subtract $d_\alpha q(w)_{\max}$. Taking minima, including $3(1-\eta)-E_{\max}$ on the upper side, gives free gaps $\delta_->0.0051575131$, $\delta_+>0.0477247618$. The two spectator offsets $d_A=A-E$, $d_B=B-E$ satisfy
\[
 d_B-\tfrac34d_A=(13a_3-9a_1-4a_4)/12\ge63/6400 .
\]
Thus at least one spectator pair is at free distance at least $\kappa=9/1600$ from $E$. Bounding both spectators separately without this relation would not suffice.

\paragraph{Isolating the targets in their proof sectors.}
In each total sector $l=z+w$ in the table, retain the four choices in which each nonzero coordinate of $l$ is assigned wholly to $z$ or to $w$. Include the inverted sectors as identical copies. The third column counts target states; the last column gives their one-based ranks within the four-state sector compression, not their globally measured indices.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
\text{branch}& l&\text{target count}&\text{local ranks}\\\midrule
 +&(1,-1,0,0)&1&4\\
 +&(1,1,0,0)&2&2,3\\
 -&(0,1,0,1)&1&1\\
 -&(1,-1,0,0)&1&3\\
 -&(1,1,0,0)&1&3
\end{array}
\]
Every omitted pair in these sectors has integer squared sum at least four. Apply \eqref{eq:block} with $T=4(1-\eta)$ and $U=E_{\max}+\rho$, $\rho=0.0003$, for the selected Ritz values below $U$. Writing $g_\pm=0.1\pm10^{-6}$, $M_+=2/[\pi^2(1-10^{-5})^4]$, the one-sided tail loss is at most
\[
 \beta_H=4g_+^2 M_+c_+/(T-U)<6.327596\times10^{-6},
\]
since the retained collision matrix has norm at most its trace $4c$.

Within each four-state matrix partition the rows into targets $P$ and others $C$, $q_C=4-|P|$. Use the preceding polynomial table restricted to these four decompositions to lower-bound the free distance $\Delta$ from $E$ of the other rows, preserving which ones are below it. For $|x-E|\le\rho$, the other block of the interacting compression has resolvent norm $\le 1/D$ with $D=\Delta-\rho-q_C g_+c_+>0$. Computation of the positive bounds is specified just below. Its inertia below $x$ is the same as that of the other free rows. The Schur complement on the target block differs from that block minus $x$ by at most
\begin{equation}
 \beta_{L,l}=g_+^2 c_+^2 D^{-1}
       \sum_{i\in P,j\in C} U_{ij}^2 .\label{eq:edge}
\end{equation}
If the edge squared Fourier argument belongs to $[x_-,x_+]$ with $0<x_-\le x_+<12$, use $U_{ij}=1-x_-/12+x_-^2/384$. The alternating series \eqref{eq:rad} gives this upper bound since the quadratic decreases on $[0,12]$ and the lower bound $1-x_+/12$ is positive. Compute $x_\pm=(1\pm10^{-5})^2(1\pm\eta)q(z_i-z_j;a^0)$. Inertia additivity for the other block and its Schur complement then brackets the corresponding ordered Ritz targets within $\beta_{L,l}$ on either side of the target-block eigenvalues, provided the bracket endpoints stay in the window. This follows by testing just below and above the respective endpoints and using min--max for the finite target matrix. The endpoints stay inside by the outer bound below.

The following bounds, in the sector order of the preceding table, also specify the finite comparisons in \eqref{eq:edge}:
\[
\begin{array}{c@{\qquad}rrrrr}
&1&2&3&4&5\\\midrule
D\text{ exceeds}&.00451743&.00463079&.27966337&.00451743&.00451743\\
\sum U_{ij}^2\text{ is below}&2.310533&3.016706&2.222047&2.321959&2.335520
\end{array}
\]
Evaluating \eqref{eq:edge} with the original unrounded endpoints gives $\beta_L=\max_l\beta_{L,l}<8.371118\times10^{-6}$ and $R_*=2\beta_L+\beta_H<2.306984\times10^{-5}$. These comparisons need only rational polynomial arithmetic, a rational enclosure of $\pi$ (for example Machin's formula with alternating arctangent tails), and squaring comparisons for $\sqrt{297}$ in $c(a^0)=\sqrt{297}/(160\pi^4)$. The enclosure is one-sided on applying the infinite tail: each true target differs from its target-block value by an amount in $[-\beta_L-\beta_H,\beta_L]$.

Set $s_*=gcF_4(\eps\sqrt{n_2})>0$. Subtract $E+gc$. The three plus target-block values, each twice by inversion, are
\[
 d_*/2-\sqrt{s_*^2+d_*^2/4},\qquad d_*,\qquad
 d_*/2+\sqrt{s_*^2+d_*^2/4}.
\]
Indeed the nonscalar two-state block has diagonal $0,d_*$ and off-diagonal $s_*$, and the singleton has diagonal $d_*$. The minus list has two zeros and four entries $d_*$. The full target energies have distance from $E$ at most $B_T=h+2g_+c_++\beta_L+\beta_H<0.000247251<\rho$, as used in the inertia comparison. With
\[
 s_-=g_-c_-\big(1-(1+10^{-5})^2 n_{2,+}/12\big),\quad
 \gamma=s_--h/2-R_*,\qquad \ell=h+R_* ,
\]
the plus doublets are separated by $\gamma>7.1035847\times10^{-5}$, and the entire minus target set has diameter at most $\ell<2.8905011\times10^{-5}$. It remains to prove that the six targets can actually be detected in the full spectrum.

\paragraph{Restoring global ordering.}
Put $J=[E-j_0,E+j_0]$ with $j_0=1/2000$. Compressing to the 33 uniformly lower states gives $\lambda_{33}(H)\le E-\delta_-+33g_+c_+<E-j_0$. Positivity gives $\lambda_{44}(H)\ge E+\delta_+>E+j_0$. Thus all targets lie in the ten entries 34--43. If a spectator pair is at or above $E+\kappa$, at most 41 free and hence 41 interacting entries lie below the top of $J$. If instead a spectator pair is at or below $E-\kappa$, the rank-35 compression gives $\lambda_{35}(H)\le E-\min(\delta_-,\kappa)+35g_+c_+<E-j_0$. In both cases $J$ contains at most eight entries, hence at most two besides the targets.

Any six consecutive entries in the ten-entry slice contain at least two targets. If their span were below $\gamma$, then $B_T+\gamma<j_0$ would put all six in $J$, where at least four of them must be targets. This is impossible in the plus case, with doublets separated by $\gamma$. In the minus case the interval of length $\ell$ containing the six targets necessarily contains six consecutive entries of the slice, even if nontargets interleave. If two multisets can be matched to accuracy $\sigma$, their $j$th order statistics differ by at most $\sigma$: the partners of the lowest $j$ entries lie below the old $j$th value plus $\sigma$, and the reverse inequality follows by symmetry. Each span therefore changes by at most $2\sigma$. Its minimum satisfies the same bound. Subtracting or adding $2\sigma$ now gives Theorem~\ref{th:prefix}. Both \eqref{eq:mass} and the spans cancel their respective common offsets.

\paragraph{A failure beyond the promise.}
In the independent relative $2\%$ weight box the plus point
\[
   a=(51/50,357/325,867/650,51/25)
\]
has $d_A=d_B=0$, $\alpha_*=103/91$, $E=323/130$. At this point the two spectator pairs can both enter the cluster. More precisely at $\alpha=103/91$, $g=0.1$, $\eps=1$, there are six singleton target or spectator states from sectors $\pm(1,-1,0,0)$, $\pm(1,0,-1,0)$ and $\pm(1,0,1,0)$ whose joint span is less than $1.606829\times10^{-5}$ in slice 34--43. For this check enumerate the same 129 free pairs at the given rational point. There are 33 below, ten at, and 86 above $E$. Apply \eqref{eq:block} to the four choices in each indicated sector with $T=4\min a_i$, $U=E+0.001$, then \eqref{eq:edge} to its one central coordinate against the other three. The six centers coincide at $E+gc$; the largest upper and lower errors together give the displayed diameter. Compressing the 33 lower states and bounding the 44th by its free value puts the six in the slice. At mass one, $g_b=0.02,\eps_b=1$, all five centroid biases have magnitude less than $10^{-6}$ by the mean bound, so allowed noise can cancel them and command $\widehat\alpha=103/91$ exactly. Thus the same decoder can output minus on an actual plus torus outside its box, even with a noiseless second reading. An unsuccessful interval bound at some intermediate box size would not, by itself, show failure. A correctly formatted prefix also cannot certify that every physical level was actually present.

\section{Finite recovery at prescribed resolution}\label{sec:compact}
We return to arbitrary flat tori, now promised to have some configuration-lattice basis whose Gram matrix lies in
\[
 \cK=\{G=G^T:mI\le G\le MI\},\qquad 0<m\le M,\quad m,M\in\Q .
\]
The basis and the volume $\sqrt{\det G}$ are not given. Define
\[
 d_T(G,H)=\inf\{r\ge0:e^{-r}G\le H\le e^rG\},\qquad
 d_Q(G,H)=\min_{U\in\mathrm{GL}(d,\Z)} d_T(G,U^THU).
\]
This is the Thompson distance followed by change of lattice basis. An error $d_Q<\delta$ gives a linear torus identification with both Lipschitz constants less than $e^{\delta/2}$.

\begin{theorem}[Resolution-dependent finite observations]\label{th:noise}
Given $d\ge1$, $m,M$ as above, and rational $\delta>0$, an offline terminating algorithm outputs finitely many positive rational control settings, the complete spectral prefix to read at each, and a positive rational combined error tolerance. If the unknown flat torus has a Gram representative $G\in\cK$ and the reported energies are within this tolerance of their calibrated predictions, the decoder outputs a rational $C\in\cK$ satisfying $d_Q(C,G)<\delta$. Errors across coordinates may be correlated. No free baseline, exact volume, or sector label is required.
\end{theorem}

The proof gives the settings and number of acquired entries as outputs of a search, not as a small prescribed list. Unlike the special protocol of Theorem~\ref{th:prefix}, it assumes absolute energy calibration. It provides neither exact classification in a continuum at fixed positive noise, nor an inverse power-law rate. Computable inversion on computably compact domains is classical \cite[Theorem 3.33]{DM}. The work here is to realize separating, uniformly computable coordinates with the permitted raw spectra and to give a stopping certificate. Finite-measurement Lipschitz results such as \cite[Theorems 2.5--2.6]{AAS} require regularity and nondegeneracy hypotheses that exact injectivity here does not imply.

\paragraph{Computing the quotient distance and nets.}
The order definition gives congruence invariance, symmetry and the triangle inequality for $d_T$. Its value is the logarithm of the larger of the largest generalized eigenvalues of $(H,G)$ and $(G,H)$. The identity matrix gives an upper bound $\log(M/m)$ for $d_Q$ on $\cK$. Every competitive $U$ obeys $m\|U\|^2\le\|U^THU\|\le M^2/m$, so a finite enumeration of unimodular matrices with entries of absolute value at most $\lceil M/m\rceil$ suffices. These facts show that $d_Q$ is a computable metric modulo integral basis change, including across automorphism loci. The quotient triangle inequality follows by composing the changes of basis. Also
\begin{equation}
 d_Q(G,H)\le d_T(G,H)\le \log(1+\|G-H\|/m)\le \|G-H\|/m.\label{eq:dist}
\end{equation}
All matrix norms here are operator norms unless a Euclidean vector norm is indicated.

For $m<M$, choose a rational grid spacing $b<(M-m)/d$. Contract $G$ toward $(m+M)I/2$ by fraction $db/(M-m)$, leaving margin at least $db/2$ at both spectral boundaries. Round the resulting symmetric entries to multiples of $b$, changing operator norm by at most $db/2$. This gives a rational grid center in $\cK$ at distance at most $db$ from $G$. All such centers are found by checking all principal minors of the two rational semidefinite inequalities inside the entry box $[-M,M]$. For $m=M$ return $mI$ without any readings. In what follows suppose $m<M$.

\paragraph{A uniform spectral enclosure.}
Choose $\eps_0=\min(1,m)/4<\sqrt m/2$. The right side bounds the injectivity radius from below on $\cK$. Enumerate rational $(\alpha,g,\eps)$ with $\alpha>0$, $0<g<1$, $0<\eps<\eps_0$, and indices $j\ge1$. Write $f_i(G)$ for the $j$th raw energy at tuple $i$. On $\R^d/\Z^d$ with metric $G$, in Fourier coordinates $(k,l)\in\Z^{2d}$ the free energy is $4\pi^2(k^TG^{-1}k+\alpha l^TG^{-1}l)$. When $k+l=k'+l'$ the collision entry is
\[
 W_{k-k'}(G)=(\det G)^{-1/2}
 F_d(2\pi\eps |G^{-1/2}(k-k')|);
\]
otherwise it vanishes. This expression uses the uniformly embedded intrinsic ball, not a coordinate box standing in for it.

Take the cube $P_R$ of coordinates with every component of $k,l$ of absolute value at most $R$. Its dimension is $D_R=(2R+1)^{2d}$. For a requested prefix of length $N$, take $R\ge N-1$; the $N$ trial states with $l=0$, $k=(a,0,\ldots,0)$, $0\le a<N$, bound the $N$th Ritz value of $A_R=P_RHP_R$ by $4\pi^2(N-1)^2/m+gM_W$. Choose a rational $U$ strictly larger. The omitted free energies are at least $4\pi^2\min(1,\alpha)(R+1)^2/M$. Increase $R$ and choose a rational lower bound $T>U$ for this expression. Since $0\le P_RWP_R\le M_WI$, the quadratic bound $M_W X-X^2\le M_W^2 I/4$ in \eqref{eq:block} gives simultaneously for $1\le j\le N$
\begin{equation}
 \mu_j(A_R)-\beta_R\le f_{(\alpha,g,\eps,j)}(G)\le \mu_j(A_R),
 \qquad \beta_R=\frac{g^2M_W^2}{4(T-U)} .\label{eq:ritz}
\end{equation}
Choose $T$ within, say, one unit of the omitted-energy bound for large $R$ to force $\beta_R\to0$. There is no gap requirement between the target eigenvalues. The low-window condition is indispensable.

All finite entries are uniformly computable from a Gram matrix supplied to arbitrary precision: the Taylor tail in \eqref{eq:rad} has a uniform geometric bound after the ratio drops below $1/2$ on the finite range of arguments, and $mI\le G$ controls inversion. Rational approximations to real symmetric entries give a known operator-error bound from the maximum absolute row sum. The ordered eigenvalues of the approximating rational matrix can be bracketed by real-root isolation with multiplicities. Their error from the entry approximations is bounded by the same operator error even at degeneracies. Together with \eqref{eq:ritz} this computes each $f_i$ to any requested accuracy.

An explicit uniform modulus is useful for the subsequent stopping rule. Put $b'=\|G-H\|$. The integral representation $G^{-1/2}=\pi^{-1}\int_0^\infty t^{-1/2}(G+tI)^{-1}\,dt$ gives $\|G^{-1/2}-H^{-1/2}\|\le b'/(2m^{3/2})$. Along the segment between $G,H$, differentiation bounds the change of $(\det G)^{-1/2}$ by $db'/(2m^{d/2+1})$. The ball integral is bounded by one and is one-Lipschitz in its vector argument. Since $|k-k'|\le2\sqrt d R$, the operator difference of the compressions is at most $L_R b'$, where one may take
\[
 L_R=\frac{8\pi^2\max(1,\alpha)d R^2}{m^2}
 +gD_R\left(\frac d{2m^{d/2+1}}+
 \frac{2\pi\eps\sqrt dR}{m^{(d+3)/2}}\right).
\]
Use $\|G^{-1}-H^{-1}\|\le b'/m^2$ on the diagonal kinetic term and the row-sum bound on the finite collision term. Thus $|f_i(G)-f_i(H)|\le L_R b'+2\beta_R$. This yields an effective uniform modulus by first increasing $R$, then decreasing $b'$. On any compact positive box of controls, the tail is also uniform in the controls (use the smallest mass and radius and largest coupling in the bounds). The finite entries there are effectively continuous jointly in the controls and $G$ by the same radial series. Hence equality at the rational tuples implies equality at every real setting in the corresponding open domain. By Theorem~\ref{th:main}, the countably many $f_i$ separate torus isometry classes. This continuity argument does not assume that the moving-ball indicators are continuous in multiplier norm.

\paragraph{Stopping and decoding.}
At stage $n\ge1$ write $e=2^{-n}$ and take the first $n$ coordinates. Construct a rational net $\mathcal C_n\subset\cK$ so fine that every $G$ has some $C$ with $d_Q(G,C)\le\delta/8$ and $|f_i(G)-f_i(C)|\le e$ for all $i\le n$. This uses \eqref{eq:dist} and the finite set of forward moduli just proved. Compute rational predictions $p_i(C)$ to absolute accuracy $e$, and upper interval endpoints for $d_Q(C,D)$ exceeding the true value by at most $2e$. For every pair $C,D$ require at least one of the following strict tests:
\[
 \text{distance upper endpoint}<\delta/2,\qquad
 \max_{i\le n}|p_i(C)-p_i(D)|>8e .
\]
Stop if all pairs pass. Otherwise increment $n$. Both comparisons are between rationals. For each distinct setting, acquire the prefix through its largest selected index. The search specifies those prefix lengths, the tolerance $e$ and the table of centers. None depends on the unknown torus.

To prove termination, the set of pairs in $\cK^2$ at distance at least $\delta/4$ is compact. If it is empty, all pairs pass the first test for large $n$. Otherwise the open sets $\{(G,H):|f_i(G)-f_i(H)|>0\}$ cover it. A finite subcover gives some $J$ such that the continuous maximum over $i\le J$ has strictly positive minimum $\Delta$ there. For $n\ge J$ with $10e<\Delta$, every such center pair passes the second test. Pairs below $\delta/4$ pass the first whenever $2e<\delta/4$. No exact real equality need be decided.

Let the rational reported readings $y_i$ differ from $f_i(G)$ by at most $e$. If control errors are present one may allocate $e/2$ to their effect using effective continuity on a small positive control box and $e/2$ to readout. Sorting a noisy prefix cannot enlarge an entrywise matching error. Return any center $C$ with $\max_i|p_i(C)-y_i|\le3e$. A covering center $C_0$ passes by the net, prediction and measurement bounds. Two passing centers differ in prediction by at most $6e$, precluding the second strict test, and therefore $d_Q(C,C_0)<\delta/2$. Consequently $d_Q(C,G)<5\delta/8<\delta$. This proves Theorem~\ref{th:noise}. If none pass, the readings violate the assumptions; passing is not a test of flat-torus membership.

\paragraph{What the calculation tests.}
In one dimension the forward construction \eqref{eq:ritz} has been evaluated for lengths $1,11/10,6/5$ at cutoffs 8 or 12, in five settings of length and cutoff. The finite sector matrices supplied 2,117 eigenvalue brackets with rational outward entry errors and exact integer inertia at their bracket endpoints. The counts at all 4,234 retained endpoints also agree with a separate check using characteristic polynomials: for a scaled symmetric matrix $A$ at endpoint $t$, sign variations in the coefficients of $\det((t-x)I-A)$ count eigenvalues below $t$, since all roots are real and none is zero there. Figure~\ref{fig:forward} shows their resulting spectral enclosures. These computations concern the forward enclosure and a finite dictionary, not a net certificate over a continuum. No implementation or run of the general-dimensional inverse selector, useful resource bound, or fixed finite injective protocol follows from them.

\begin{figure}[!htb]
\centering% Generated by figures/make_figures.py from exact inputs.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round, line join=round]
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (-0.29000,2.79000) {Three lengths at cutoff 8};
\fill[plateink] (-0.10000,2.16000) circle[radius=2.0pt];
\node[anchor=west,font=\footnotesize] at (0.04000,2.16000) {1};
\draw[plateteal,fill=white,line width=1.0pt] (1.04500,2.10500) rectangle (1.15500,2.21500);
\node[anchor=west,font=\footnotesize] at (1.24000,2.16000) {2, 3};
\fill[platewarm] (2.90000,2.24200)--(2.98200,2.16000)--(2.90000,2.07800)--(2.81800,2.16000)--cycle;
\node[anchor=west,font=\footnotesize] at (3.04000,2.16000) {4, 5};
\node[anchor=west,font=\footnotesize\itshape] at (4.10000,2.16000) {ordered indices};
\draw[plategray!42,thin] (0.80000,-0.16000) -- (0.80000,1.72000);
\node[font=\footnotesize] at (0.80000,-0.45000) {0};
\draw[plategray!42,thin] (2.50000,-0.16000) -- (2.50000,1.72000);
\node[font=\footnotesize] at (2.50000,-0.45000) {20};
\draw[plategray!42,thin] (4.20000,-0.16000) -- (4.20000,1.72000);
\node[font=\footnotesize] at (4.20000,-0.45000) {40};
\draw[plategray!42,thin] (5.90000,-0.16000) -- (5.90000,1.72000);
\node[font=\footnotesize] at (5.90000,-0.45000) {60};
\node[anchor=east] at (0.53000,1.50000) {$1$};
\draw[plategray!30] (0.80000,1.50000) -- (5.98500,1.50000);
\fill[plateink] (0.80848,1.50000) circle[radius=2.0pt];
\draw[plateteal,fill=white,line width=1.0pt] (4.10912,1.44500) rectangle (4.21912,1.55500);
\fill[platewarm] (5.84203,1.58200)--(5.92403,1.50000)--(5.84203,1.41800)--(5.76003,1.50000)--cycle;
\node[anchor=east] at (0.53000,0.86000) {$11/10$};
\draw[plategray!30] (0.80000,0.86000) -- (5.98500,0.86000);
\fill[plateink] (0.80771,0.86000) circle[radius=2.0pt];
\draw[plateteal,fill=white,line width=1.0pt] (3.52596,0.80500) rectangle (3.63596,0.91500);
\fill[platewarm] (4.96767,0.94200)--(5.04967,0.86000)--(4.96767,0.77800)--(4.88567,0.86000)--cycle;
\node[anchor=east] at (0.53000,0.22000) {$6/5$};
\draw[plategray!30] (0.80000,0.22000) -- (5.98500,0.22000);
\fill[plateink] (0.80706,0.22000) circle[radius=2.0pt];
\draw[plateteal,fill=white,line width=1.0pt] (3.08236,0.16500) rectangle (3.19236,0.27500);
\fill[platewarm] (4.30260,0.30200)--(4.38460,0.22000)--(4.30260,0.13800)--(4.22060,0.22000)--cycle;
\node[font=\footnotesize] at (2.97000,-0.87000) {Energy};
\node[anchor=west,font=\sffamily\bfseries,text=plateink] at (6.95000,2.79000) {Ground energy at length 1};
\node[anchor=west,font=\footnotesize\itshape] at (6.95000,2.16000) {Enclosure endpoints};
\draw[plategray!42,thin] (8.30000,-0.16000) -- (8.30000,1.72000);
\node[font=\footnotesize] at (8.30000,-0.45000) {40};
\draw[plategray!42,thin] (9.09000,-0.16000) -- (9.09000,1.72000);
\node[font=\footnotesize] at (9.09000,-0.45000) {50};
\draw[plategray!42,thin] (9.88000,-0.16000) -- (9.88000,1.72000);
\node[font=\footnotesize] at (9.88000,-0.45000) {60};
\draw[plategray!42,thin] (10.67000,-0.16000) -- (10.67000,1.72000);
\node[font=\footnotesize] at (10.67000,-0.45000) {70};
\draw[plategray!42,thin] (11.46000,-0.16000) -- (11.46000,1.72000);
\node[font=\footnotesize] at (11.46000,-0.45000) {80};
\draw[plategray!42,thin] (12.25000,-0.16000) -- (12.25000,1.72000);
\node[font=\footnotesize] at (12.25000,-0.45000) {90};
\node[anchor=east,font=\footnotesize] at (8.12000,1.50000) {$R=8$};
\draw[plateteal,line width=1.5pt] (8.90631,1.50000) -- (12.01774,1.50000);
\draw[plateteal,line width=1.1pt] (8.90631,1.37000) -- (8.90631,1.63000);
\draw[plateteal,line width=1.1pt] (12.01774,1.37000) -- (12.01774,1.63000);
\node[anchor=east,font=\footnotesize] at (8.12000,0.55000) {$R=12$};
\draw[platewarm,line width=1.5pt] (10.77580,0.55000) -- (12.01300,0.55000);
\draw[platewarm,line width=1.1pt] (10.77580,0.42000) -- (10.77580,0.68000);
\draw[platewarm,line width=1.1pt] (12.01300,0.42000) -- (12.01300,0.68000);
\node[] at (10.08000,-0.87000) {$10^6(E_1-0.0997)$};
\end{tikzpicture}\par
\caption{Forward enclosures in one dimension at $(\alpha,g,\eps)=(3/2,1/10,1/10)$. Left: at cutoff $R=8$, each row places the first five energies for the indicated length. Indices 2 and 3 share an enclosure, as do 4 and 5. Symbols mark interval midpoints; the widths are below the symbol size. Right: the endpoints of the ground-energy enclosure for length 1 can be resolved on a finer scale. The shorter interval uses cutoff 12. Neither panel is an inverse search.}\label{fig:forward}
\end{figure}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis and critique. Astra 6.2 assisted with manuscript preparation and the reproducible figures. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}